\documentclass[aps,prl,reprint,10pt,amsmath,amssymb,superscriptaddress,floatfix]{revtex4-2}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{graphicx}
\usepackage{amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black,
  pdftitle={Spin Diffusion from Initial Fluctuations in the Easy-Axis XXZ Chain},
  pdfauthor={Jiaxu Wen}]{hyperref}

\newtheorem{theorem}{Theorem}

\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\spnorm}[1]{\|#1\|_{\mathrm{sp}}}

\begin{document}

\title{Spin Diffusion from Initial Fluctuations in the Easy-Axis XXZ Chain}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.1.0, 31 December 2026}

\begin{abstract}
We prove that in the spin-$1/2$ easy-axis XXZ chain ($\Delta>1$) at zero field and every fixed inverse temperature $0\le\beta<\infty$, the longitudinal Drude weight vanishes and the spin diffusion coefficient is strictly positive and finite. Products of initial conserved fluctuations predict the entire regular current in the microscopic spatial-sum norm, with thermodynamic limit first and a triangular time window. The variance rate $B$ of the displacement follows from physical Euler velocity spectra of spin-$s/2$ transfer charges as $s\to\infty$. The same crossing kernel determines the first gradient correction at time $L\tau$ and a translation of the spin fluctuation field at time $L^2\tau$. Averaging this translation over its equilibrium Gaussian law yields a heat kernel with coefficient $B/2$. Preparations of bounded thermal likelihood agreeing within every energy eigenspace and on any prescribed number of windows of diameter $o(L^2)$ can still give distinct diffusion-scale spin means.
\end{abstract}

\maketitle

\section{Introduction and Operational Protocol}
\label{sec:intro}

Diffusive transport in an isolated, translation-invariant integrable quantum magnet poses a sharp microscopic question: when neither external baths nor dynamical stochastic kicks are present, what degrees of freedom carry the diffusive spin current? Does any independent current noise survive once initial ballistic fluctuations are accounted for? Kinetic arguments~\cite{Gopalakrishnan2018}, hydrodynamic projection formulas~\cite{Doyon2019,DeNardis2018,Medenjak2019,Doyon2025}, and ballistic fluctuation theory~\cite{Yoshimura2026} attribute diffusive broadening of spin in the easy-axis Heisenberg XXZ chain to random crossings of ballistically moving quasiparticles. Turning this physical picture into a microscopic theorem at positive temperature requires controlling the entire thermal current variance in the original lattice norm---including an upper bound that rules out variance escaping into arbitrarily large bound states or non-hydrodynamic fluctuations---and establishing strict positivity at every finite inverse temperature.

We consider the spin-$1/2$ easy-axis XXZ chain on $\mathbb{Z}$ with $S_x^a=\sigma_x^a/2$, $z_x=S_x^z$, coupling $J\ne 0$, anisotropy $\Delta=\cosh\eta>1$ ($0<\eta<\infty$), and lattice spacing and $\hbar$ set to unity:
\begin{equation}
\begin{split}
h_x &= J\bigl(S_x^x S_{x+1}^x + S_x^y S_{x+1}^y + \cosh\eta\, z_x z_{x+1}\bigr), \\
H &= \sum_x h_x, \qquad j_x = J\bigl(S_x^x S_{x+1}^y - S_x^y S_{x+1}^x\bigr).
\end{split}
\label{eq:model}
\end{equation}
With the Heisenberg derivation $D=i[H,\cdot]$ and time evolution $\alpha_t(X)=e^{itH}Xe^{-itH}$, positive current flows to the right according to $\dot z_x=Dz_x=j_{x-1}-j_x$. The negative easy-axis branch $\Delta<-1$ follows by rotating alternate spins by $\pi$ about the $z$ axis and reversing $J$, preserving the continuity structure. Fix any inverse temperature $0\le\beta<\infty$, explicitly including infinite temperature $\beta=0$, and let $\omega$ be the zero-field Gibbs state proportional to $e^{-\beta H}$ obtained by taking the thermodynamic (infinite-line) limit first. Total spin fluctuates freely in $\omega$, and the static longitudinal susceptibility
\begin{equation}
\chi = \sum_{x\in\mathbb{Z}} \omega(z_0 z_x)
\label{eq:chi}
\end{equation}
is finite and strictly positive at every finite temperature.

For centered local observables $X,Y$, define spatial-sum classes $[X]$ with inner product
\begin{equation}
\langle [X], [Y]\rangle_{\mathrm{sp}} = \sum_{x\in\mathbb{Z}} \omega(X^\dagger Y_x)_c
\label{eq:sp-inner}
\end{equation}
in the uncut infinite-line state $\omega$, where $\omega(A B)_c=\omega(AB)-\omega(A)\omega(B)$ and $Y_x$ is the translate of $Y$ by $x$. Complete this Hilbert space before defining the orthogonal projection $\Pi$ onto all time-invariant spatial classes. The regular diffusive current increment at time $T>0$ is
\begin{equation}
R_T^{\mathrm{reg}} = \frac{1}{\sqrt{T}}\int_0^T (1-\Pi)[j(t)]\,dt,
\label{eq:Rreg}
\end{equation}
together with the unprojected increment $R_T=T^{-1/2}\int_0^T [j(t)]\,dt$. The squared norm $\spnorm{R_T^{\mathrm{reg}}}^2$ measures a two-sided triangular Kubo window that resolves frequencies of order $1/T$ through a squared sinc filter, thereby fixing the zero-frequency limit even without an absolute time-integrability bound. Adding the discrete gradient of a bounded local polarization to the spin density alters the integrated current only by boundary endpoints of order $O(T^{-1/2})$ and leaves the limit unchanged. Moreover, the symmetrized covariance of the Hermitian increment and the canonical (Kubo--Mori) inner product yield the same limiting variance because the canonical multiplier $\tanh(\beta\omega'/2)/(\beta\omega'/2)$ differs from unity by at most $C\beta^2\omega'^2$ while $[H,R_T]$ is an $O(T^{-1/2})$ endpoint (Supplemental Material, Sec.~D7).

To test whether initial ballistic fluctuations exhaust the diffusive current, prepare at $t=0$ spatially summed products of conserved fluctuations supported on intervals proportional to $T$ (taking Hermitian representatives or real and imaginary parts of ordered products). The order of limits is fixed operationally:
\begin{enumerate}
\item take the thermodynamic limit first;
\item send $T\to\infty$ at fixed scaled windows and fixed local approximants;
\item refine the approximants and close the resulting prediction subspace in the spatial-sum norm.
\end{enumerate}
The independent current variance is the infimum of the limiting mean-square prediction error. While a nonzero remainder for an incomplete list of modes would remain inconclusive, a vanishing error for an explicit subspace proves exhaustion for every larger prediction space in the same norm.

The diffusion coefficient is determined by an independent Euler-scale protocol that makes no reference to spin-packet broadening. Let $Q_s^0(I;0)$ denote the physical spin-chain observable obtained by taking the normalized auxiliary trace of the interval rapidity derivative $iM_I^\dagger\partial_u M_I$ of the unitary spin-$s/2$ transfer sweep at zero rapidity (Sec.~\ref{sec:sweep}); the auxiliary trace is part of the definition of this lattice operator, so no auxiliary register is measured. For sufficiently large $s$, normalizing by its bulk equilibrium density mean $\mu_s$ and centering yields the interval charge $Q_s(I)=Q_s^0(I;0)/\mu_s-\omega(Q_s^0(I;0)/\mu_s)$, whose bulk density class $q_s$ is time invariant and spin-flip even. In the microscopic momentum representation on the anchor fiber $\mathcal{K}$ (Sec.~\ref{sec:control}), the generator $L(k)=L(0)+kV+O(k^2)$ defines the invariant projection $\Pi=1_{\{0\}}(L(0))$ and the bounded self-adjoint Euler velocity operator $C=\Pi V\Pi|_{\Pi\mathcal{K}}$ with spectral resolution $E(dv)=d1_{(-\infty,v]}(C)$. For each fixed $s$, the Euler velocity measure of $q_s$ is read physically from the long-wavelength two-point function at momentum $p/T$ and time $T$,
\begin{equation}
\langle q_s, e^{ipC} q_s\rangle = \lim_{T\to\infty} \langle q_s, e^{iT L(p/T)} q_s\rangle,
\label{eq:euler-cf}
\end{equation}
or equivalently from interval waves of length proportional to $T$. Define the signed crossing kernel and variance-rate constant by
\begin{equation}
\begin{split}
b(u) &= \lim_{s\to\infty} \int \bigl(1_{u+v>0} - 1_{u>0}\bigr)\, E(dv) q_s, \\
B &= \int_{-\infty}^{\infty} \|b(u)\|_{\mathcal{K}}^2\,du = \lim_{s\to\infty} \langle q_s, |C| q_s\rangle.
\end{split}
\label{eq:bB-def}
\end{equation}
Here $b\in L^2(\mathbb{R};\Pi\mathcal{K})$ converges strongly even though the unweighted vectors $q_s$ need not converge in $\mathcal{K}$.

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{crossing.pdf}
\caption{(a) A mode with $v_+>0$ crosses the cut from $(-v_+T,0)$ with positive weight; a mode with $v_-<0$ crosses from $(0,|v_-|T)$ with negative weight. (b) At $t=L^2\tau$ the even field on scale $L^2$ displaces the spin profile on scale $L$ by $X_\tau$. The test $f(y+X_\tau)$ shifts to the left for $X_\tau>0$. Its equilibrium average is heat smoothing. Curves illustrate a Gaussian test.}
\label{fig:crossing}
\end{figure}

\begin{theorem}[Exhaustion, vanishing Drude weight, and finite positive diffusion]
\label{thm:main-kubo}
For the easy-axis XXZ chain~\eqref{eq:model} at zero field and any fixed $0\le\beta<\infty$, the limits in~\eqref{eq:bB-def} exist, the longitudinal Drude weight vanishes ($\Pi[j]=0$), and the regular Kubo variance satisfies
\begin{equation}
\lim_{T\to\infty} \spnorm{R_T^{\mathrm{reg}}}^2 = \chi B, \qquad 0 < B < \infty.
\label{eq:kubo-val}
\end{equation}
Moreover, letting $b_m$ be local Hermitian spin-flip-even step approximants to $b$ with a shrinking coincidence strip around $h=0$ removed,
\begin{equation}
\lim_{m\to\infty}\limsup_{T\to\infty}
\spnorm{R_T^{\mathrm{reg}} - \frac{1}{\sqrt{T}}\sum_h \bigl[b_m(-h/T)_0 z_h\bigr]}^2 = 0.
\label{eq:exhaustion}
\end{equation}
\end{theorem}

The signed interval $1_{u+v>0}-1_{u>0}$ in~\eqref{eq:bB-def} counts initial spin-flip-even fluctuations crossing a given spin from left to right minus those crossing from right to left, as illustrated in Fig.~\ref{fig:crossing}(a). Because squaring the ballistic pair predictor in~\eqref{eq:exhaustion} accounts for the entire regular weight $\chi B$, the independent current variance is identically zero; adding thermal noise of the same strength on top of the ballistic fields would double-count the transport. Integrating out the even field in a reduced description still represents its effect as a random displacement whose variance grows at rate $B$, corresponding to the heat-equation diffusion constant
\begin{equation}
D_{\mathrm{heat}} = \frac{B}{2},
\label{eq:Dheat}
\end{equation}
whereas the variance-rate convention in Appendix~2, Eqs.~(S1)--(S3) of Ref.~\cite{Yoshimura2026} uses $B=2D_{\mathrm{heat}}$.

The same crossing kernel governs spin dynamics on both macroscopic clocks: on the ballistic clock $t=L\tau$ it fixes the $O(L^{-1})$ first diffusive gradient and strong vector change of smooth spin observables, while on the diffusion clock $t=L^2\tau$ it acts by rigidly translating the local spin fluctuation field by an even Gaussian displacement $X_\tau$ of variance $B\tau$ [Fig.~\ref{fig:crossing}(b)]. In Sec.~\ref{sec:initial} we construct bounded-likelihood perturbations of $\omega$ agreeing inside every energy eigenspace and on any prescribed number $p$ of windows of diameter $o(L^2)$ that produce a nonzero limiting difference in diffusion-scale spin fluctuations.

The complete technical proofs appear in the Supplemental Material, organized into Secs.~D0--D10.1 together with three self-contained appendices supplying fixed-charge Euler propagation (Appendix~A), unitary transfer-sweep and wall identities (Appendix~B), and the homogeneous positive-field equilibrium input used solely for strict positivity (Appendix~C).

\section{Correlated Thermal Sweeps and Nested Projections}
\label{sec:sweep}

\subsection{Why growing auxiliary spins and positive temperature are nontrivial}

Two structural obstructions separate a positive-temperature proof from formal fixed-index or infinite-temperature calculations (Supplemental Material, Sec.~D0). First, even given exact Euler propagation for each fixed spin-$s/2$ auxiliary charge and operator wall identities with error $P_s e^{-\gamma s}$ (where $P_s$ denotes a generic polynomial bound in $s$ that may vary from line to line), integrating the current over time $T$ amplifies that wall error to $\sqrt{T}\,P_s e^{-\gamma s}$. To make this bound small we take $s$ of order $A\log T$ with $A\gamma>1$. Fixed-$s$ convergence alone does not control a growing cutoff: in an orthogonal ladder, a unit-norm remainder placed at the last retained index escapes every fixed test. Excluding such escaping variance into a moving family of long strings requires a uniform two-size comparison valid up to arbitrarily long times.

Second, at $\beta=0$ each incoming physical spin is independent and tracial, so advancing an auxiliary line acts site by site as a unital quantum channel with singular gap of order $s^{-2}$. At $\beta>0$ the Gibbs state correlates neighboring spins across every cut. Paying a bounded constant $C>1$ per bond split in a chain of $n$ steps incurs an exponential penalty $C^n$ that overwhelms an $O(s^{-2})$ relaxation rate. We avoid repeated bond splitting by comparing projections onto nested past algebras across a single cut, invoking a tracial spin only in a one-step leakage inequality.

\subsection{Defect frames and the nested-projection gap}

Following Supplemental Material, Sec.~D1 and Appendix~B, set $a=(s+1)\eta/2$, $Z_d=s/2-d$ ($d=0,\dots,s$), $[d]=\sinh(d\eta)/\sinh\eta$, and $E|d\rangle=\sqrt{[d][s+1-d]}|d-1\rangle$. In the physical $\{|\uparrow\rangle,|\downarrow\rangle\}$ basis, the unitary spin-$s/2$ gate is
\begin{equation}
\begin{split}
L_s(u) &= \frac{1}{i|\sin(u+ia)|} \\
&\quad\times
\begin{pmatrix}
\sin[u+i\eta(\tfrac{1}{2}+Z)] & i\sinh\eta\,E^\dagger \\
i\sinh\eta\,E & \sin[u+i\eta(\tfrac{1}{2}-Z)]
\end{pmatrix}.
\end{split}
\label{eq:gate}
\end{equation}
We use $U=L_s(u)$ for a single line, $U=L_r(v)L_s(u)$ (with $4s\le r\le 16s$) for two lines, and a direct sum of $L_s(0)$ and $L_s(u)$ on a control qubit for the diffusion-clock twist. With $c=J\sinh\eta/2$ and common rapidity derivative $\partial$, define the defect Hamiltonian at cut $x$ by
\begin{equation}
\begin{split}
H_x &= H + V_x, \\
V_x &= U_{x+1}^\dagger h_x U_{x+1} - h_x + ic\, U_{x+1}^\dagger \partial U_{x+1}.
\end{split}
\label{eq:Hx}
\end{equation}
Because $[E,E^\dagger]=[2Z]$, the local identity $i[h_x,U_{x+1}U_x]=c((\partial U_{x+1})U_x - U_{x+1}\partial U_x)$ holds, so the sweep $M_x=U_x\cdots U_{p+1}$ intertwines the defect Hamiltonians: $H_x M_x = M_x H_p$. Differentiating in the rapidity of line $i$ gives the uncentered cut density $a_{i,x}=iU_x^\dagger\partial_i U_x$, the rightward current $k_{i,x}=-\partial_i V_x$, and exact continuity after pulling both back to a common starting cut $p$. Crucially, the operator norm of $V_x$ and of any fixed number of gate derivatives near $u=0$ is bounded independently of $s$.

In a finite open box with the auxiliary memory at interior cut $p$, the Gibbs density of $H_p$ maps under $M_x$ exactly to the Gibbs density of $H_x$, including the partition function. The infinite-line defect state $\omega_{\mathrm{fr}}$ is therefore stationary under cut translations and defect dynamics. Sliding the starting cut arbitrarily far to the left and invoking Gibbs clustering removes the local defect on any fixed incoming physical word (and on its fixed-time or bounded imaginary-time translates), proving exact equality between $\omega_{\mathrm{fr}}$ and $\omega$ on all incoming physical moments.

Below, $C$ and $c$ in estimates denote generic positive constants, distinct from the velocity operator and the signed exchange scale. In finite volume with normalized Gibbs density $\rho$, write $\sigma^b X=\rho^b X\rho^{-b}$ and $N_p(X)=\|X\rho^{1/p}\|_{\mathfrak{S}_p}$, so $N_2(X)=\|X\|_2$ is the state two-norm. Schatten--H\"older and strip interpolation give
\begin{equation}
\begin{aligned}
 N_2(XY) &\le N_4(X) N_4(\sigma^{-1/4}Y),\\
 N_4(X) &\le N_2(X)^{1/3} N_8(X)^{2/3}.
\end{aligned}
\label{eq:holder}
\end{equation}
By the one-dimensional complex-time locality bound of Theorem~2.3 in Ref.~\cite{PerezGarcia2020} and the boundary-expansional framework of Secs.~3--4 in Ref.~\cite{Bluhm2021}, bounded modular translates of a length-$l$ frame-local word grow in norm by at most $C e^{Cl}$ and admit radius-$m$ approximations with factorial error $C e^{Cl}\epsilon_m$, $\epsilon_m=C^{m+1}/\lfloor m/C_0\rfloor!$, with constants independent of the auxiliary dimension $s+1$. The same factorial locality holds for the cut expansional $E=e^{-\beta H_x}e^{\beta H_x^0}$ and its inverse, where $H_x^0$ removes the bounded terms crossing cut $x$ and decouples the memory into a normalized trace. Half-time expansionals give a two-sided comparison $C^{-1}\rho^0\le\rho\le C\rho^0$ at any single cut, which we apply only a bounded number of times per inequality.

Let $\mathcal{P}_x$ be orthogonal projection in the uncentered state Hilbert space onto the past algebra through cut $x$, including memory; identifying frames by $M_x$ makes these past spaces nested (Supplemental Material, Sec.~D2). For a centered future word $Y$ at cut $n$ with $\|Y\|\le 1$, the normal equation at cut $x$ reads
\begin{equation}
\mathcal{P}_x Y = \tr_R(Y E\rho_R^0)\bigl[\tr_R(E\rho_R^0)\bigr]^{-1},
\label{eq:Px}
\end{equation}
where $\rho_R^0$ is the isolated normalized right Gibbs density. Conjugating $B=\tr_R(E\rho_R^0)$ by $e^{\pm\beta H_L^0/2}$ yields a positive operator with uniformly bounded norm and inverse with factorial local approximants, so the resolvent identity localizes $\mathcal{P}_x Y$ to memory plus the last $d$ output spins up to operator error $C\epsilon_d$, uniformly in the support length of $Y$.

Set $p_x=\|\mathcal{P}_x Y\|_2$. For $x+d+1\le n$, pulling the radius-$d$ approximant of $\mathcal{P}_{x+d}Y$ back to cut $x$ places it in the future at $x$. By a single product comparison at cut $x$, the distance between past and future words bounds the distance to a pure memory matrix $B_x$:
\begin{equation}
\|\mathcal{P}_x Y - B_x\|_2 \le C\Bigl(\sqrt{p_{x+d}^2 - p_x^2} + \epsilon_d\Bigr).
\label{eq:B-approx}
\end{equation}
Comparing $B_x$ and $B_{x+1}$ across the single intermediate site $x+1$ decouples one spin at fixed cost and gives
\begin{equation}
\|B_x - U_{x+1}^\dagger B_{x+1} U_{x+1}\|_{2,\mathrm{tr}}
\le C\Bigl(\sqrt{p_{x+d+1}^2 - p_x^2} + \epsilon_d\Bigr).
\label{eq:one-step}
\end{equation}
Only in~\eqref{eq:one-step} does the single-spin tracial channel $\Phi(X)=\tr_{\mathrm{spin}}(U^\dagger X U)/2$ enter. As verified by a path Poincar\'e bound on its reflecting-walk diagonal and boundary deficit on off-diagonals (Supplemental Material, Sec.~D2), the single-line $u=0$ channel $\Phi$ has singular norm at most $1-c_\eta/(s+1)^2$ on traceless memory matrices, and the mixed channel $X\mapsto \tr_{\mathrm{spin}}(L_s(0)^\dagger X L_s(u))/2$ retains this gap on spin-flip-odd matrices for $|u|\le c_\eta'/(s+1)^2$. Projecting off the pure memory in~\eqref{eq:one-step} therefore controls $p_x^2$ by the \emph{increment} of squared projection norms:
\begin{equation}
p_x^2 \le C(s+1)^2\bigl(p_{x+d+1}^2 - p_x^2 + \epsilon_d^2\bigr).
\label{eq:proj-gap}
\end{equation}
Iterating~\eqref{eq:proj-gap} over a gap $g$ with $d=\lfloor\sqrt{g}\rfloor$ yields $p_x\le P_s\exp[-c\sqrt{g}/(s+1)^2]$, which upgrades via~\eqref{eq:Px} to operator norm and gives stretched-exponential clustering across a gap $g$:
\begin{equation}
|\omega_{\mathrm{fr}}(X^\dagger Y)| \le P_s e^{-c\sqrt{g}/(s+1)^2}\|X\|_2\|Y\|,
\label{eq:gap-decay}
\end{equation}
both for single-gate centered words and for odd off-diagonal insertions of the controlled gate.

\subsection{Noncommuting moments, normalization, and wall identities}

Without traciality or independent spins, higher moments of sums $S_I=\sum_{i\in I} c_i X_i$ ($|c_i|\le 1$) of centered translates of a fixed-size cut word obey
\begin{equation}
N_p\Bigl(\sigma^b\sum_{i\in I} c_i X_i\Bigr) \le P_{s,p,b}\sqrt{|I|}, \qquad p=2,4,8,\dots
\label{eq:Np-bound}
\end{equation}
(Supplemental Material, Sec.~D3). To prove~\eqref{eq:Np-bound}, expand the trace difference $N_p(S_i)^p - N_p(S_{i-1})^p$; terms with at least two new letters cost $P_s(1+\max_j N_p(S_j))^{p-2}$ by H\"older, while each linear term is rotated into $\Tr[\rho X_i^\dagger \prod_{\nu=1}^{p-1}\sigma^{b_\nu}(S_{i-1}^{\#_\nu})]$ ($0\le b_\nu\le 1$) and telescoped backwards. At distance $d$, truncating each shifted word to the past algebra before $i-\lfloor d/2\rfloor$ leaves factorial shell tails, while projecting $X_i$ onto that past algebra invokes the summable operator-norm decay from~\eqref{eq:proj-gap}.

Let $Q_s^0(I;u)$ denote the normalized memory trace of $iM_I^\dagger\partial_u M_I$. Exchanging two lines in the symmetric gauge of Sec.~2 in Ref.~\cite{Bytsko2003} (converted to gauge~\eqref{eq:gate} with $O(s+r)$ crossing-derivative cost in Supplemental Material, Appendix~B) yields the operator comparison and join bounds
\begin{equation}
\begin{split}
\Bigl\|\sum_{x\in I} a_{s,x} - Q_s^0(I;u)\Bigr\| &\le P_s, \\
\|Q_s^0(IJ) - Q_s^0(I) - Q_s^0(J)\| &\le P_s,
\end{split}
\label{eq:join}
\end{equation}
and lets us transfer~\eqref{eq:Np-bound} to physical interval charges (including bounded modular shifts) and to double-sweep currents by placing each line last without needing a mixing gap for two distinct memories.

At positive temperature the density mean $\mu_s(u)=\omega_{\mathrm{fr},u}(a_s)$ cannot be evaluated from tracial wall weights. Instead, write $\mu_s=\mu_s(0)$ and $P_x=2z_x-(Z_x-Z_{x-1})$ (Sec.~D4). Near each auxiliary wall ($|Z|\approx s/2$), Eq.~\eqref{eq:gate} gives $a_s=\sgn(Z)P+O(P_s e^{-\gamma s})$ and $N_2(P)\le C/\sqrt{s}$, whence $\langle Z\circ P\rangle = (s/2)\mu_s + O(1/s) + O(P_s e^{-\gamma s})$ for Jordan product $X\circ Y=(XY+YX)/2$. Telescoping $Z_0$ backwards against $z_1$ and bounding its $P_0$ term by its small state norm and summable Gibbs clustering gives $\langle Z_0 z_1\rangle = 2\sum_{j\ge 1}\omega(z_0 z_j) + o_s(1)$. Stationarity of $Z^2$ then yields $\langle Z_0\circ P_1\rangle = 2\langle Z_0 z_1\rangle + \tfrac{1}{2}\langle(2z_1-P_1)^2\rangle = 2\chi + o_s(1)$. Combined with a direct lower bound $\chi>0$ (from $\omega(S_i^- S_i^+)=1/2$ tested by a quasi-local left representative) and wall-patch conjugation by $e^{iu\varepsilon G}$ ($G=Z+2\sum_{y>x}z_y$) inside the isolated-halves expansion, we obtain
\begin{equation}
s\mu_s \longrightarrow 4\chi > 0, \qquad
|\mu_s(u)-\mu_s| + |\omega_{\mathrm{fr},u}(k_s)| \le P_s e^{-\gamma s}
\label{eq:norm}
\end{equation}
for $|u|\le u_0$, where $k_s$ is the unscaled flux.

Dividing the zero-rapidity rows by $\mu_s$, write $(1,0)+B_s$ with centered row $B_s=(b_s,k_s)$, denote the incoming spin row by $\mathsf{S}=(z,j)$, set $\bar l_x=(l_x+l_{x-1})/2$, and define the antisymmetric density-current product $W((a,k),(b,l))=a\circ\bar l-\bar k\circ b$. The state-independent wall identities (Supplemental Material, Sec.~D4 and Appendix~B) state that both $W((1,0)+B_s,\mathsf{S})$ and $W((1,0)+B_s,(1,0)+B_r)$ have the form
\begin{equation}
D V + \nabla U + E, \qquad \|U\|+\|V\|\le P_s, \quad \|E\|\le P_s e^{-\gamma s},
\label{eq:wall-id}
\end{equation}
with separate fixed-range cut representatives.

\section{Controlling Large Auxiliary Spins and Exhausting the Current}
\label{sec:control}

\subsection{Two-size continuation at exponential intermediate time}

Integrating~\eqref{eq:wall-id} directly against time $T$ forces $s\asymp A\log T$. To prevent variance from migrating into large-$s$ sectors, we pair~\eqref{eq:wall-id} with microscopic Euler propagation (Supplemental Material, Sec.~D5 and Appendix~A). For any two centered conserved rows $(a,k)$ and $(b,l')$, letting $F_x=\sum_{l<y\le x}a_y$, summation by parts gives
\begin{equation}
\begin{split}
\sum_{l<x\le r'} W\bigl((a,k),(b,l')\bigr)_x
&= D\sum_{l<x\le r'} \bar F_x\circ b_x \\
&\quad + F_{r'}\circ l'_{r'} - k_l\circ\sum_{l<x\le r'} b_x.
\end{split}
\label{eq:row-int}
\end{equation}
Bisecting an ordered triangle of length $n$ into rectangles and applying~\eqref{eq:holder} and~\eqref{eq:Np-bound} bounds the triangle in $N_p$ by $P_s n\log(2n)$. Averaging~\eqref{eq:row-int} over $n$ starts in $[-2n,-n)$ and $n$ ends in $[n,2n)$, dividing by mean length, integrating over time $t$, substituting~\eqref{eq:wall-id}, and setting $n=\lceil t^{2/3}\rceil$ proves for $t\ge 2$
\begin{equation}
\begin{split}
N_p\!\left(\int_0^t j_0(u)\,du\right),&\quad N_p\bigl((\alpha_t-1)(Q_r-Q_s)(I)\bigr) \\
&\le P_s\bigl(1 + t^{1/3}\log(2t) + t e^{-\gamma s}\bigr).
\end{split}
\label{eq:subdiff}
\end{equation}
Choosing $s\asymp A\log t$ with $A\gamma>1$ already yields the sub-square-root $O(t^{1/3}\log^d(2t))$ bound for the integrated spin current.

To construct the Euler operator $C$ at positive temperature (Supplemental Material, Appendix~A), let $E_x$ be orthogonal projection in the centered uncut Gibbs Hilbert space onto the right half-chain from site $x$, and anchor observables by $E_x-E_{x+1}$. By the separated marginal ratio of Proposition~8.1 in Ref.~\cite{Bluhm2021}, left words at distance $m$ have $O(e^{-cm})$ projection norm, so the anchors exhaust the space and yield continuous Fourier symbols taking values in the anchor fiber $\mathcal{K}$, whose zero-momentum inner product coincides with~\eqref{eq:sp-inner}. Deleting the bond across cut $x$ changes the Liouvillian by a bounded operator, so the generator symbol admits a bounded-difference expansion
\begin{equation}
\begin{split}
L(k) &= L(0) + kV + O(k^2), \qquad \Pi = 1_{\{0\}}(L(0)), \\
C &= \Pi V\Pi|_{\Pi\mathcal{K}}, \qquad e^{itL(p/t)} q \longrightarrow e^{ipC} q \quad (q\in\Pi\mathcal{K}).
\end{split}
\label{eq:euler-op}
\end{equation}
The limit follows via Duhamel by approximating $(1-\Pi)V e^{iupC}q$ in the dense range of $L(0)$ and integrating by parts without requiring any relaxation rate. Writing $Q_s(I)$ through dyadic interval joins via~\eqref{eq:join} produces a continuous symbol $q_s(k)=q_s+O(P_s\sqrt{|k|})$ with $q_s\in\Pi\mathcal{K}$, while~\eqref{eq:subdiff} and Parseval imply $Cz=0$ for the spin vector $z\in\Pi\mathcal{K}$. Consequently, for any fixed $q\in\Pi\mathcal{K}$, a scaled interval field divided by $\sqrt{T}$ evolves at time $T\tau$ strongly in state two-norm to the initial field weighted by
\begin{equation}
\int 1_I(u + \tau v)\, E(dv) q, \qquad E(dv) = d1_{(-\infty,v]}(C).
\label{eq:interval-euler}
\end{equation}

Now set $w=q_r-q_s$ ($4s\le r\le 16s$) and choose an intermediate exponential time $u=e^{\lambda s}$ with $0<\lambda<\gamma$. Evaluating~\eqref{eq:subdiff} on intervals of length $\lfloor u\rfloor$ and applying Parseval on $|k|\le 1/u$ gives $\bigl(\int_{-1}^1 \|(e^{iuL(p/u)}-1)w\|^2 dp\bigr)^{1/2} \le P_s u^{-1/6}$. As the map $p\mapsto e^{iuL(p/u)}w$ is $P_s$-Lipschitz, averaging on width $u^{-1/9}$ gives a uniform bound $P_s u^{-1/10}$ on the middle half for the difference from $w$. Expanding at $p=u^{-1/20}$ with remainder $O(P_s p^2)$ gives
\begin{equation}
\left\|u^{-1}\int_0^u e^{iaL(0)} V w\,da\right\| + \|Cw\| \le P_s u^{-1/20}.
\label{eq:Cw-bound}
\end{equation}
Telescoping time increments of duration $u$ on the \emph{same fixed vector} $w$ at $k=p/t$ continues~\eqref{eq:Cw-bound} to all times $t\ge u^2=e^{2\lambda s}$. Integrating the resulting Fourier difference against $dp/p^2$ gives, for some $c_0>0$ and all intervals $|I|\le t^2$,
\begin{equation}
N_2\bigl((\alpha_t-1)(Q_r-Q_s)(I)\bigr) \le P_s e^{-c_0 s}\sqrt{t}, \qquad t \ge e^{2\lambda s},
\label{eq:two-size}
\end{equation}
with a fourth-norm exponent $c_0/3$ for $|I|\le t$ by~\eqref{eq:holder} and~\eqref{eq:Np-bound}.

\subsection{Block reduction and exhaustion in the physical norm}

In the single frame, Eq.~\eqref{eq:gap-decay} bounds the squared spatial norm of a centered length-$m$ word with two-norm $a$ and operator norm $b$ by $(2m+2d+1)a^2 + P_s b^2 e^{-c\sqrt{d}/(s+1)^2}$. Set $Y_h=[b_{s,0}\circ z_h]$ and $M_h=[b_{s,0}\circ j_h - k_{s,0}\circ z_{h+1}]$, so $DY_h=M_{h-1}-M_h$ and $[W(B_s,\mathsf{S})]=(M_{-1}+M_0)/2$. Averaging $M_{H_n}$ over $H_n=2n+U'-U$ ($U,U'$ independent uniform on $[0,n)$) gives $\spnorm{\mathbb{E}M_{H_n}}\le P_s/\sqrt{n}$. With $w_n(h)=\Pr(H_n\ge h)$, Eq.~\eqref{eq:wall-id} implies (Supplemental Material, Sec.~D6)
\begin{equation}
\begin{gathered}
 \spnorm{R_T + \frac{\alpha_T-1}{\sqrt{T}}\sum_{h=1}^{3n} w_n(h) Y_h} \\
 \le P_s\Bigl(T^{-1/2}+\sqrt{T/n}+\sqrt{T}\,e^{-\gamma s}\Bigr),
\end{gathered}
\label{eq:sep-id}
\end{equation}
where for $h>0$ the two factors of $Y_h$ commute and the frame norm on physical sums agrees with the uncut physical norm.

Introduce block cells $I_i=(ib,(i+1)b]$ ($1\le b\le n$), spin sums $Z(I)=\sum_{x\in I} z_x$, and the purely physical block-pair observable
\begin{equation}
F_s(T;n,b) = -\frac{\alpha_T-1}{b\sqrt{T}}
\sum_{i=1}^{\lceil 3n/b\rceil} w_n(ib)\,\bigl[Q_s(I_0) Z(I_i)\bigr].
\label{eq:Fs}
\end{equation}
Replacing the frame sum in~\eqref{eq:sep-id} by $-F_s(T;n,b)$ incurs error at most $P_s\bigl(\sqrt{b/T}+(n/b)^{3/2}T^{-1/2}\bigr)$. In a correlated thermal state, controlling the near-diagonal ramp on $[1,b]$ and cell interpolation errors without assuming independent spins relies on decomposing each positive-separation strip into bisected triangles and rectangles: a separated rectangle of side $l$ retains spatial norm $O(P_s l^{3/2})$ with no logarithmic loss by applying~\eqref{eq:gap-decay} selectively to the rightmost spin block for intermediate shifts and splitting both rectangles for large shifts, after which~\eqref{eq:join} replaces frame blocks by physical $Q_s(I_0)$.

For common block parameters $1\le b\le T$, $b\le n\le T^2$ and $T\ge e^{2\lambda s}$, combining~\eqref{eq:two-size},~\eqref{eq:subdiff}, and~\eqref{eq:holder} bounds the time change of a single $(s,r)$ difference pair in $N_2$ by $P_s\sqrt{b}(\sqrt{T}e^{-c_0 s/3} + T^{1/3}\log^d(2T))$, and finite-cone localization upgrades this to spatial norm at cost $C\sqrt{n+T}$. We now fix an explicit ladder of approximants: step along $s=4^m$ up to the first $s_*(T)\ge A\log T$ ($A\gamma>1$), choose $\lambda$ with $8A\lambda<1$, and set $n_s=\lceil T e^{\delta s}\rceil$ and $b_s=\lfloor T e^{-\delta s}\rfloor$ with $3\delta<c_0/3$ and $12A\delta<1/12$. Entering~\eqref{eq:sep-id} at the top index $s_*(T)$ and telescoping down from $4s$ to $s$ (changing $s$ at the smaller scales, then adjusting scales at $4s$ with no wall error) proves that for some $c_2>0$,
\begin{equation}
\limsup_{T\to\infty} \spnorm{R_T - F_s(T; n_s, b_s)} \le P_s e^{-c_2 s}.
\label{eq:ladder}
\end{equation}
Equation~\eqref{eq:ladder} rules out escaping variance: every large-$s$ tail is uniformly suppressed before taking $s\to\infty$.

Finally (Supplemental Material, Sec.~D7), at fixed $s$ and scaled endpoints $d=e^{-\delta s}$, $N=e^{\delta s}$, we replace the evolved interval factors in~\eqref{eq:Fs} by their Euler limits~\eqref{eq:interval-euler} (spin stays static because $Cz=0$). Fourth-norm convergence of the replacement errors uses~\eqref{eq:holder},~\eqref{eq:Np-bound}, and uniform limiting eighth moments of centered local Hermitian sums, bounded through connected-cumulant summability and the Araki--Lieb--Thirring trace-power inequality. For any simple even kernel $a$, the four-point sum of $T^{-1/2}\sum_h [a(h/T)_0 z_h]$ has summable $O(1/T)$ connected cumulant and vanishing crossed pairing by spin-flip parity, leaving $\chi\int\|a(r)\|_{\mathcal{K}}^2 dr$. Differencing the continuous ramp $w_{d,N}$ in the relative coordinate $r=h/T$ yields the kernel $\int (w_{d,N}(r)-w_{d,N}(r-v))E(dv)q_s$, which converges to $b(-r)$ since $1_{-r+v>0}-1_{-r>0}=1_{r>0}-1_{r-v>0}$ almost everywhere in $r$. By~\eqref{eq:Cw-bound}, $\||C|^{1/2}(q_r-q_s)\|^2\le \|q_r-q_s\|\|C(q_r-q_s)\|$ decays exponentially in $s$, proving convergence of both $b(u)$ and $B$ in~\eqref{eq:bB-def}. Combining~\eqref{eq:ladder} with local Hermitian step approximants $b_m\to b$ establishes~\eqref{eq:exhaustion} and $\lim_{T\to\infty}\spnorm{R_T}^2=\chi B < \infty$; since any nonzero $\Pi[j]$ would produce linear growth $T\spnorm{\Pi[j]}^2$, this also proves $\Pi[j]=0$ and hence $R_T^{\mathrm{reg}}=R_T$.

\section{Strict Positivity at Every Finite Temperature}
\label{sec:positivity}

Finiteness of $B$ and the exhaustion theorem~\eqref{eq:exhaustion} require no Bethe-ansatz calculation. To establish strict positivity $B>0$ at every $0\le\beta<\infty$, introduce the conserved energy current $e_x=i[h_{x-1},h_x]$ (whose periodic sum commutes with $H$; Supplemental Material, Sec.~D7) and the mixed static three-point correlation
\begin{equation}
W_\beta = \sum_{x,y\in\mathbb{Z}} \omega(j_0 e_x z_y) = \chi \int_{-\infty}^{\infty} \langle e, b(u)\rangle\,du.
\label{eq:Wbeta}
\end{equation}
The second equality follows by pairing~\eqref{eq:exhaustion} with $T^{-1/2}\sum_{|h|\le v_* T}[e_0 z_h]$ for $v_*$ exceeding twice the propagation and velocity bounds, noting that $\sum_{x,y}\omega(j_0(t)e_x z_y)$ is time independent. By Cauchy--Schwarz on~\eqref{eq:bB-def} and~\eqref{eq:Wbeta}, any $\beta$ with $W_\beta\ne 0$ immediately satisfies $B>0$.

At infinite temperature, only nearest-neighbor hopping terms in $e_x=J\Delta(z_{x-1}j_x+j_{x-1}z_{x+1})+\cdots$ survive the trace, giving $W_0=J^3\cosh\eta/16\ne 0$. Moreover, $W_\beta$ is the mixed derivative $\partial_\alpha\partial_h\omega_{\beta,h,\alpha}(j_0)|_{h=\alpha=0}$ in the translation-invariant finite-range Gibbs state with exponent
\begin{equation}
-\beta H + h\sum_x z_x + \alpha\sum_x e_x.
\label{eq:biased-gibbs}
\end{equation}
By Theorem~2.1(ii) of Ref.~\cite{Araki1969}, local expectations are real analytic in $(\beta,h,\alpha)$, and uniform finite-interval stretched-exponential clustering from Theorem~1, Eq.~(18) of Ref.~\cite{Kimura2024} justifies differentiating the connected sums through degree three under the infinite-volume limit. Real analyticity and $W_0\ne 0$ alone could still permit isolated zeros of $W_\beta$ at positive temperatures.

We exclude all zeros using only the \emph{homogeneous} equilibrium equations and calibrated rightward current of the biased state~\eqref{eq:biased-gibbs} at positive magnetic field $h>0$ and small $\alpha$ (Supplemental Material, Sec.~D7.1 and Appendix~C). This biased state enters solely as a proof device for the zero-field slope $W_\beta$. Following standard thermodynamic Bethe ansatz (TBA) notation in this section, work on the circle of length $\pi$ with bare string kernels $a_s(u)=\sinh(s\eta)/[\pi(\cosh(s\eta)-\cos 2u)]$, energies $E_s=-2\pi c a_s$, bare current driving $b_s^{\mathrm{bare}}=-c a_s'$, convolution $S$ by the $\pi$-periodized kernel $[2\eta\cosh(\pi u/\eta)]^{-1}$ (of mass $1/2$), positive-integer adjacency $I_{sr}=\delta_{s,r+1}+\delta_{s,r-1}$ killed at zero, and scattering kernel $\mathcal{T}_{sr}=(1-\delta_{sr})a_{|s-r|}+2\sum_{i=1}^{\min(s,r)-1}a_{|s-r|+2i}+a_{s+r}$. With filling $\theta_s=(1+e^{\varepsilon_s})^{-1}$ (omitting the first term at $s=r$) and positivity-preserving operator $K=SI(1-\theta)$, the homogeneous pseudoenergy, dressed density and flux columns $(g,w)$, and equilibrium magnetization and spin current $(m,j_{\mathrm{th}})$ satisfy 
\begin{equation}
\begin{split}
\varepsilon_s &= sh + \beta E_s + \alpha c E_s' + \bigl(\mathcal{T}\log(1+e^{-\varepsilon})\bigr)_s, \\
(g,w) &= (a,b^{\mathrm{bare}})-\mathcal{T}[\theta(g,w)]\\
&= \mathbf{e}_1(S,-cS')+K(g,w),\\
(m,j_{\mathrm{th}}) &= (\tfrac{1}{2},0) - \sum_{s=1}^\infty s \int \theta_s (g_s, w_s)\,du.
\end{split}
\label{eq:tba}
\end{equation}
The source $\mathbf e_1$ acts on the first row. In the negative log weight the conserved energy current has symbol $-cE_s'$, giving the drive $+\alpha cE_s'$. Appendix~C obtains the pressure from the physical trace at fixed fugacity order. For derivatives in the negative log weight, the thermal derivative of the spin current equals the magnetization derivative in the energy-current direction~\cite{bridge}. Taking the energy bias to the polarized vacuum fixes the additive current constant. Since $\int\mathcal{T}_{sr}=2\min(s,r)-\delta_{sr}$, the row limit is $\lim_{s\to\infty}\int(g_s,w_s)\,du=2(m,j_{\mathrm{th}})$.

The limits must be ordered: \emph{positive bias $h>0$ first, row limit $s\to\infty$ next, and field limit $h\downarrow 0$ last}. At fixed $h>0$, $\varepsilon_s-sh$ is uniformly bounded in $s$ and small $\alpha$, so $\theta_s\le C e^{-sh}$. Applying $1-SI$ to the pseudoenergy equation and iterating against the killed-walk Green kernel (bounded by $2\min(s,r)$ in row supremum norms) justifies differentiating~\eqref{eq:tba} in $\alpha$, yielding $\partial_\alpha\varepsilon=2\pi c\,w$ and the positive linear recursion
\begin{equation}
X = \frac{1}{2\pi c}\,\partial_\alpha w = K X + F, \qquad
F = SI\bigl[\theta(1-\theta)w^2\bigr] \ge 0,
\label{eq:pos-rec}
\end{equation}
at $\alpha=0$, together with $\lim_{s\to\infty}\int X_s\,du = 2\partial_\alpha j_{\mathrm{th}}(h,0)/(2\pi c)$.

To obtain a lower bound uniform as $h\downarrow 0$ at $\alpha=0$, vary $\beta$ from $0$ at fixed $h>0$. The same linear difference majorant gives $|\varepsilon_s(\beta,h)-\varepsilon_s(0,h)|\le 2\pi|c|\beta a_s$, while at $\beta=0$ the exact solution is $1+e^{\varepsilon_s}=[\sinh((s+1)h/2)/\sinh(h/2)]^2$. Hence $\theta_s$ and $1-\theta_s$ are uniformly bounded below on rows $s=1,2$ for small $h>0$. Furthermore, $\liminf_{h\downarrow 0}\int w_1^2\,du>0$: otherwise compactness of fixed rows (from $|w_s|\le Cg_s\le Ca_s$ and the smoothing kernel $S$) would produce a subsequential limit with $w_1=0$, forcing $w_s=0$ for all $s\ge 2$ by iterating the homogeneous equation killed at $s=1$, contradicting the first-row source $-cS'\not\equiv 0$ at finite $\eta$.

Because the periodized kernel $S$ has a strictly positive minimum on the circle, the first-row contribution to $F_2$ is bounded below by a positive constant independent of small $h>0$. Propagating $F_2$ back to row $1$ gives $(KF)_1 = S[(1-\theta_2)F_2] \ge c_* S$ for some $c_*>0$ independent of $h$. By positivity of $K$,
\begin{equation}
X \ge \sum_{n=0}^{\infty} K^n (KF) \ge c_* \sum_{n=0}^{\infty} K^n (\mathbf{e}_1 S) = c_* g.
\label{eq:X-lower}
\end{equation}
Taking $s\to\infty$ at fixed $h>0$ yields $(2\pi c)^{-1}\partial_\alpha j_{\mathrm{th}}(h,0)\ge c_* m(h)$. Dividing by $h$, using $\partial_\alpha j_{\mathrm{th}}(0,\alpha)=0$ by spin reversal, and letting $h\downarrow 0$ finally proves
\begin{equation}
\frac{W_\beta}{2\pi c} \ge c_* \chi > 0, \qquad 0 < B < \infty.
\label{eq:W-pos}
\end{equation}
Both $W_\beta$ and $c$ have the sign of $J$, so~\eqref{eq:W-pos} holds for either sign of $J$. As a byproduct, repeating the two-row bound at any fixed $h>0$ (where $m(h)>0$ by convexity) shows $\partial_\alpha j_{\mathrm{th}}(h,0)\ne 0$, confirming a nonzero ballistic spin-current overlap with $e$ whenever a finite magnetic bias is applied.

\section{The Two Macroscopic Clocks}
\label{sec:clocks}

\subsection{Ballistic clock: first diffusive gradient}

To extract the first diffusive correction at ballistic times $T=L\tau$ ($\tau>0$) without relying on a zero-wavenumber extrapolation (Supplemental Material, Sec.~D8), set $J_t(k)=\int_0^t e^{iuL(k)}j(k)\,du$. Duhamel's formula on~\eqref{eq:euler-op} and~\eqref{eq:kubo-val} give
\begin{equation}
\|J_t(k) - J_t(0)\| \le C|k|(t + t^{3/2}).
\label{eq:J-lip}
\end{equation}
At $k=p/T$, subdivide $[0,T]$ into $m$ blocks of duration $t=T/m$. Placing the translation phase $e^{-ikx}$ on the spin coordinate in~\eqref{eq:exhaustion}, truncating the anchor series to degree $C_* t$ by the separated projection bound of Sec.~\ref{sec:control}, and applying Bernstein's inequality for trigonometric polynomials bounds the shift from zero momentum by $C|p|/m+o(1)$ at fixed $p$. Refining the local approximants at fixed $m$, evolving each block via~\eqref{eq:interval-euler} (where the directed relative intervals $[iv/m,(i+1)v/m]$ concatenate cleanly across the $m$ blocks since $Cz=0$), and sending $m\to\infty$ proves
\begin{equation}
\begin{split}
\lim_{T\to\infty} \frac{1}{T}\|J_T(p/T)\|^2 &= \chi B, \\
\widehat{S}_{zz}^{\mathrm{can}}(p/T, T) &= \chi - \frac{\chi B p^2}{2T} + o(T^{-1}).
\end{split}
\label{eq:ballistic-S}
\end{equation}
Here the canonical structure factor decrement is $\tfrac{1}{2}|e^{ik}-1|^2\|J_T(k)\|_{\mathrm{can}}^2$, where $\|J_T(k)\|_{\mathrm{can}}^2-\|J_T(k)\|^2=O(1)$ before dividing by $T$.

For smooth compactly supported test functions $f,g$, add a small static source $h\sum_x f(x/L)z_x$ to $-\beta H$ and differentiate at $h=0$ \emph{before} taking $L\to\infty$. Equation~\eqref{eq:ballistic-S} and polynomial domination from~\eqref{eq:J-lip} yield the ballistic linear response
\begin{equation}
\begin{gathered}
\left.\frac{d}{dh}\frac{1}{L}\sum_x g(x/L)\,\omega_h\bigl(z_x(L\tau)\bigr)\right|_{h=0} \\
= \chi\!\int gf - \frac{\chi B\tau}{2L}\!\int g'f' + o(L^{-1}).
\end{gathered}
\label{eq:ballistic-resp}
\end{equation}
Retaining the vector rather than taking the squared norm in the $m$-block subdivision proves the state-$N_2$ representation
\begin{equation}
\begin{gathered}
\sum_x g(x/L)\bigl(z_x(L\tau) - z_x\bigr) \\
\simeq \iint g'(y)\, Z(dy)\, \mathcal{Y}\bigl(du; b((u-y)/\tau)\bigr),
\end{gathered}
\label{eq:ballistic-vec}
\end{equation}
where $Z(dy)$ and $\mathcal{Y}(du;\cdot)$ denote initial scaled spin and even fields on length $L$ (with rectangles formed by products of sums divided by $L$, omitting a shrinking diagonal strip) and limiting squared norm $\chi B\tau\int |g'|^2$. Consequently, for any family of initial density matrices $\lambda_L$ with uniformly bounded thermal Hilbert--Schmidt dual norm $\|\lambda_L\rho^{-1/2}\|_{\mathfrak{S}_2}\le C$, the $O(L^{-1})$ \emph{change} of the weak spin mean at $t=L\tau$ is fixed completely by the initial spin-even pair functional~\eqref{eq:ballistic-vec}, with any initial one-point bias retained separately.

\subsection{Diffusion clock: finite twist and strong field translation}

At diffusion times $T=L^2\tau$ ($\tau>0$), test spin fluctuations on length scale $L$ via
\begin{equation}
Z_L(f) = \frac{1}{\sqrt{L}} \sum_{x\in\mathbb{Z}} f(x/L)\, z_x.
\label{eq:ZL}
\end{equation}
First set $\tau=1$. Deriving the diffusion-scale propagator requires a separate spectral-twist calculation (Supplemental Material, Sec.~D9), in which the temporal edge uses an even cut while the spatial edges rely on the odd controlled-gate projection gap of Sec.~\ref{sec:sweep}. Fix $s=s_*(T)\ge A\log T$ with $A$ increased once so that $P_s e^{-\gamma s}$ beats every fixed power of $T$ appearing below, and set $u=\xi/(\mu_s L)$ for $\xi$ in a compact interval.

\emph{Even time edge.}---Write $K_s(x,T)=\int_0^T k_s(x,t;u)\,dt$ with flux normalized by $\mu_s(0)$. Averaging the continuity identity $K_s(0,T)-K_s(x,T)=(\alpha_T-1)\sum_{0<y\le x}a_{s,y}/\mu_s$ over $1\le x\le N=\lfloor T^{1+1/20}\rfloor$, bounding the $|u|\le P_s/L$ variation via truncated dyadic joins, telescoping~\eqref{eq:two-size} to fixed size $s'$, and applying~\eqref{eq:interval-euler} on a ramp of length $M_{\mathrm{ramp}}T$ (sending $M_{\mathrm{ramp}}\to\infty$ before $s'\to\infty$) yields, uniformly on compact $\xi$ sets,
\begin{equation}
\frac{1}{\sqrt{T}}\int_0^T k_s(0,t;u)\,dt \simeq \mathcal{Y}_T(b),
\label{eq:cut-flux}
\end{equation}
where $\mathcal{Y}_T(b)$ is represented by $T^{-1/2}\sum_x b_{\mathrm{app}}(x/T)_x$ on scale $T=L^2$ for local approximants to~\eqref{eq:bB-def} and $\simeq$ denotes vanishing $N_2$ error in successive local approximations (Sec.~D9.1). Taking the starting cut $p$ far to the left and defining $M_x=M_x(0)$, $N_x=M_x^\dagger M_x(u)$, the twisted evolution $\mathcal{A}_t^u X = e^{itH_p(0)}X e^{-itH_p(u)}$, and the unitary cocycle
\begin{equation}
Y_t = (\mathcal{A}_t^u N_0) N_0^\dagger = M_0^\dagger e^{itH_0(0)} e^{-itH_0(u)} M_0,
\label{eq:Yt}
\end{equation}
all intertwiner ratios have uniformly bounded right multiplication on the thermal $N_p$ spaces (by switching parameter-dependent boundary expansionals at the ends). The logarithmic derivative $iY_T^\dagger\partial_\xi Y_T$ equals minus the normalized integral in~\eqref{eq:cut-flux} conjugated by $N_0$. Controlling the commutator with the prefix $iM_0(u)^\dagger\partial_u M_0(u)$ via~\eqref{eq:join}, block coloring, and strip interpolation shows that the effect of conjugation by $N_0$ vanishes in $N_2$ on any fixed Hermitian approximant $X_T$ of $\mathcal{Y}_T(b)$. Solving the differential equation for $Y_T^\dagger$ with the generator on its left (so uniform right multiplication by $Y_t^\dagger$ avoids operator bounds on modular translates of $e^{-i\xi X_T}$) yields
\begin{equation}
N_2(\partial_\xi Y_T) + N_2(\partial_\xi Y_T^\dagger) = O(1), \qquad Y_T^\dagger \simeq e^{-i\xi X_T}.
\label{eq:Yt-exp}
\end{equation}

\emph{Odd spatial edges.}---With $D_u X=iH_p(0)X-iX H_p(u)$, multiply the middle insertions of $\nabla N_x$ and $D_u N_x$ on the left by $\sgn(Z)$ at the cut and by $i/(2u)$ (reversing the sign on the temporal insertion) to form spin-flip-odd words $d_x^u, l_x^u$ (Sec.~D9.2). They obey the temperature-independent twisted continuity identity (Supplemental Material, Sec.~D9.2)
\begin{equation}
\begin{gathered}
\|D_u d_x^u + l_x^u - l_{x-1}^u\| \le P_s e^{-\gamma s}, \\
d_x^0 = z_x - \tfrac{1}{2}\nabla Z_x + O(P_s e^{-\gamma s}).
\end{gathered}
\label{eq:odd-cont}
\end{equation}
Put $D_x=d_x^u N_0^\dagger$ and $\widetilde{D}_x=e^{i\xi x/L}D_x$. Realizing $d_x^u$ as the off-diagonal block of the controlled two-rapidity gate, the odd-sector projection gap~\eqref{eq:gap-decay}, moment bound~\eqref{eq:Np-bound}, and a triangle bisection for the prefix derivative yield, on any subinterval of length $n\le 2T^2$ inside $|x|\le 2n$ with $|c_x|\le 1$,
\begin{equation}
\begin{gathered}
N_4\!\left(\sum c_x \widetilde{D}_x\right) \le P_s\sqrt{n}, \\
N_2\!\left(\sum c_x \partial_\xi\widetilde{D}_x\right) \le \frac{P_s n\log(2n)}{L}.
\end{gathered}
\label{eq:odd-bounds}
\end{equation}

\emph{Replacement in the thermal norm.}---Represent a smooth test with compact Fourier support as $f(X)=\int\phi(\xi)e^{-i\xi X}d\xi$ (Sec.~D9.3). Summing~\eqref{eq:odd-cont} over $[-N,N]$ ($N=\lceil T^2\rceil$), evolving under $\mathcal{A}_T^u$, multiplying on the right by $N_0^\dagger Y_T^\dagger$ so that $(\mathcal{A}_T^u d_x^u)N_0^\dagger = \alpha_T(D_x)Y_T$ cancels $Y_T^\dagger$ on the final-time side while leaving $D_x Y_T^\dagger$ at time zero, dividing by $\sqrt{L}$, and integrating against $\phi(\xi)$ shifts the spatial boundary to $o(1)$ by one integration by parts in $\xi$. Integrating by parts on dyadic shells $|x|\ge T^{3/5}$ using~\eqref{eq:odd-bounds}, replacing $\widetilde{D}_x$ by $d_x^0$ and then by $z_x$ on $|x|<T^{3/5}$, truncating the remaining spin sum to $|x|\le ML$ at error $O(M^{-1/2})$, and omitting the supports of $X_T$ meeting $[-2ML,2ML]$ (an $O_M(L^{-1/2})$ error) proves weak replacement against every test $B_0$ with bounded $N_4(B_0^\dagger)$ and shifts.

Let
\begin{equation}
U_L(f) = \frac{1}{\sqrt{L}} \sum_{|x|\le ML} z_x\, f(x/L + X_T),
\label{eq:UL}
\end{equation}
with the central strip $[-2ML,2ML]$ omitted from $X_T$. By Gibbs clustering across the gap of order $ML$ and the Gaussian limit of $X_T$ (Sec.~D7), both $\alpha_T Z_L(f)$ and $U_L(f)$ have limiting squared state norm $\chi\int|f|^2$ after refining $X_T$ and sending $M\to\infty$. Crucially, $B_0=(\alpha_T Z_L(f))^\dagger$ itself is an $N_4$-admissible test by stationarity and~\eqref{eq:Np-bound}; inserting it evaluates the cross term without invoking traciality and drives $N_2(\alpha_T Z_L(f)-U_L(f))$ to zero. Rescaling to $T=L^2\tau$ and removing the smooth Fourier cutoff yields our second main result.

\begin{theorem}[Diffusion-clock field translation and heat kernel]
\label{thm:diffusion}
Fix $0\le\beta<\infty$, $\tau>0$, and smooth compactly supported $f,g$. With $T=L^2\tau$, approximate $X_\tau=\mathcal{Y}(b(\cdot/\tau))$ by $X_T=L^{-1}\sum_x b_{\mathrm{app}}(x/T)_x$ omitting all supports meeting $[-2ML,2ML]$. The sequential limit ($L\to\infty$ first, then local refinement $b_{\mathrm{app}}\to b$ in $L^2$ at fixed $M$, and $M\to\infty$ last) satisfies
\begin{equation}
\lim_{M\to\infty}\lim_{b_{\mathrm{app}}\to b}\limsup_{L\to\infty}
N_2\bigl(\alpha_{L^2\tau} Z_L(f) - U_L(f)\bigr) = 0,
\label{eq:strong-trans}
\end{equation}
written compactly as $\alpha_{L^2\tau} Z_L(f) \simeq Z(f(\cdot+X_\tau))$. In the equilibrium limit, $X_\tau$ is independent of the central spin field and Gaussian of variance $B\tau$, yielding
\begin{equation}
\begin{gathered}
\lim_{L\to\infty}\omega\bigl(Z_L(g)\,\alpha_{L^2\tau} Z_L(f)\bigr) \\
= \chi \int g(X)\, \bigl(e^{D_{\mathrm{heat}}\tau\partial_X^2} f\bigr)(X)\,dX,
\end{gathered}
\label{eq:heat-kernel}
\end{equation}
with $D_{\mathrm{heat}}=B/2$, and canonical linear response gives the same limit.
\end{theorem}

The sign in~\eqref{eq:UL} is fixed by the ordered product $D_xY_T^\dagger$: in the Fourier representation the exponent is $-i\xi(x/L+X_T)$. The translated test therefore has the argument $y+X_\tau$ [Fig.~\ref{fig:crossing}(b)]. A single translation acts on the entire tested spin field at this clock time. The heat kernel emerges upon averaging over the equilibrium Gaussian law of $X_\tau$.

\section{Sufficient Initial Data and Exact-Matching Coherences}
\label{sec:initial}

\subsection{One-time record at bounded dual norm}

For initial states $\lambda_L$ with uniformly bounded thermal dual norm $\|\lambda_L\rho^{-1/2}\|_{\mathfrak{S}_2}\le C$, Cauchy--Schwarz in Theorem~\ref{thm:diffusion} implies that equality of the initial functional
\begin{equation}
f \longmapsto \mathbb{E}_{\mathrm{in}}\bigl[Z\bigl(f(\cdot+X_\tau)\bigr)\bigr]
\label{eq:suff}
\end{equation}
(understood through the sequential limits of~\eqref{eq:UL}) is both necessary and sufficient for equality of all one-time spin fluctuation means at $t=L^2\tau$ (Supplemental Material, Sec.~D10). For example, a smooth tilt with $0<c_1\le F\le c_2$, $\rho^{1/2}F(Z_L(g))\rho^{1/2}/\Tr[\rho F(Z_L(g))]$, satisfies $C^{-1}\rho\le\lambda_L\le C\rho$, hence has bounded dual norm; by the logarithmic-mean bound
\begin{equation}
\bigl\|[\rho^{1/2}, X]\bigr\|_{\mathfrak{S}_2} \le \frac{\beta}{2}\, N_2\bigl([H,X]\bigr)
\label{eq:rho-comm}
\end{equation}
for Hermitian $X$, one can commute $\rho^{1/2}$ past $Z_L(g)$ or a normalized energy-current interval sum with vanishing error. For $F$ with finite first absolute Fourier moment, this gives a Gaussian reweighting of the initial spin alone.

\subsection{Exact matching across energy blocks and local windows}

We now construct two bounded-likelihood preparations that agree within each energy eigenspace and on all joint reductions of a prescribed number of short windows, yet give distinct diffusion-scale spin means (Supplemental Material, Sec.~D10.1).

Fix any integer $p\ge 2$ and set $m=p+1$ and $T=L^2$. Work either on open boxes of polynomial size with boundaries at distance at least $T^2$ from all sources and light cones, or take the thermodynamic limit first (all commutator bounds below are local and uniform in volume). Consider the real conserved overlap $b_e(u)=\langle e,b(u)\rangle$, which is nonzero on a set of positive measure by~\eqref{eq:Wbeta} and~\eqref{eq:W-pos}. On a half-axis where $b_e$ does not vanish identically, let $v_*>0$ be the essential outer edge of $|b_e|$'s support. Pick $m-1$ disjoint interior intervals $I_1,\dots,I_{m-1}$ away from $0$ and $v_*$ with $\int_{I_i} b_e(u)\,du\ne 0$. Choose $\lambda>0$ small enough that Lieb--Robinson cones of radius $3v_{\mathrm{LR}}\lambda$ around the intervals, the origin, and the edge are pairwise disjoint, and place $I_m$ strictly inside $(1-\lambda)v_*<|u|<v_*$ with $\int_{I_m} b_e(u)\,du\ne 0$. Choose a smooth real compactly supported function $g$ and form the product of $m+1$ centered contractions
\begin{equation}
\begin{gathered}
A = \sin Z_L(g)\prod_{i=1}^{m} \frac{\sin C_i - \omega(\sin C_i)}{2}, \\
C_i = \frac{1}{\sqrt{T}}\sum_{x\in T I_i} e_x.
\end{gathered}
\label{eq:A-prod}
\end{equation}
Enclose each factor $A_i$ ($i=0,\dots,m$, with $A_0=\sin Z_L(g)$) in a disjoint region $D_i$ with margins exceeding $2v_{\mathrm{LR}}\lambda T$, and let $A_i^{\mathrm{sep}}(u)$ evolve $A_i$ under the isolated Hamiltonian of a central subregion with margins $>3v_{\mathrm{LR}}\lambda T/2$. For $0\le u\le\lambda T$, finite propagation ensures that $A^{\mathrm{sep}}(u)=\prod_{i=0}^m A_i^{\mathrm{sep}}(u)$ matches $\alpha_u A$ and its commutator with $H$ up to $O(\mathrm{poly}(T)e^{-cT})$ in operator norm.

At positive temperature, separated thermal blocks are correlated and cannot be treated as exact tensor products. We repair every interior partial trace \emph{exactly} before taking a Hamiltonian commutator. Cut $H$ at the endpoints of all $D_i$ to form the product Gibbs state $\rho_0=\bigotimes_{i=0}^m\rho_i\otimes\rho_{\mathrm{rest}}^0$. The boundary ratio $V=\rho_0^{-1/2}\rho^{1/2}$ has factorial tails around the cuts; let $V_d$ truncate $V$ to distance $d=\lfloor\sqrt{T}\rfloor$ from the cuts, let $B_i\subset D_i$ be the boundary strips of width $2d$, and let $G_i=D_i\setminus B_i$ be the interior. Setting
\begin{equation}
\begin{split}
R_i &= \rho_i^{1/2} A_i^{\mathrm{sep}}(u) \rho_i^{1/2}, \quad
R_i' = R_i - \rho_{G_i}^0 \otimes \Tr_{G_i} R_i, \\
R'(u) &= V_d^\dagger \Bigl(\bigotimes_{i=0}^{m} R_i' \otimes \rho_{\mathrm{rest}}^0\Bigr) V_d
\end{split}
\label{eq:Rprime}
\end{equation}
(in physical spatial order, with $\rho_{G_i}^0$ the isolated normalized Gibbs state on $G_i$) enforces $\Tr_{G_i} R'(u)=0$ identically for every $i=0,\dots,m$. Testing $\Tr_{G_i} R_i$ on boundary matrix units and clustering across the margins of width $O(T)$ shows $\|\Tr_{G_i}R_i\|_1\le C e^{-cT+O(d)}$; together with the factorial shell estimate of $\rho_0^{1/2}V_d\rho^{-1/2}-\mathbb{I}$, this shows that $E_u=\rho^{-1/2}R'(u)\rho^{-1/2}-\alpha_u A$ satisfies, for every fixed $k>0$,
\begin{equation}
\|E_u\|+\|[H,E_u]\|=o(T^{-k}).
\label{eq:Rprime-acc}
\end{equation}

Now define the two initial preparations ($0<\epsilon<1/3$)
\begin{equation}
\lambda_\pm = \rho \pm \epsilon\left(-i\left[H, \int_0^{\lambda T} R'(u)\,du\right]\right).
\label{eq:lambda-pm}
\end{equation}

\begin{theorem}[Exact matching with distinct diffusion-scale fluctuations]
\label{thm:matching}
Fix $0\le\beta<\infty$ and any integer $p\ge 2$. For sufficiently large boxes in the above sequence, the operators $\lambda_\pm$ in~\eqref{eq:lambda-pm} are normalized positive states satisfying:
\begin{enumerate}
\item[(i)] uniformly bounded thermal likelihood in both directions ($C^{-1}\rho\le\lambda_\pm\le C\rho$);
\item[(ii)] exact agreement with $\rho$ inside every energy eigenspace;
\item[(iii)] exact equality of the full joint reduced density matrices of $\lambda_+$ and $\lambda_-$ on every collection of $p$ spatial windows of diameter $o(L^2)$;
\item[(iv)] a nonzero limit of $\Tr[(\lambda_+-\lambda_-)\alpha_{L^2\tau} Z_L(f)]$ (equivalently a nonzero coefficient of $L^{-1/2}$ in weak spin density) on an open interval of $\tau>0$ for a suitable smooth compact test $f$.
\end{enumerate}
\end{theorem}

Property~(i) follows directly from~\eqref{eq:Rprime-acc} because the relative perturbation is $A-\alpha_{\lambda T}A+o(1)$ in operator norm with $\|A\|\le 1$; property~(ii) holds identically because $\lambda_\pm-\rho$ is a commutator with $H$. For property~(iii), each local bond term of $H$ meets at most one of the $m+1=p+2$ disjoint interiors $G_i$; any $p$ windows of diameter $o(L^2)$ therefore miss at least one untouched interior $G_j$, and tracing over $G_j$ annihilates the perturbation exactly.

For property~(iv), Eq.~\eqref{eq:Rprime-acc}, stationarity, the commutator bound~\eqref{eq:rho-comm}, and Theorem~\ref{thm:diffusion} show that for $\tau>\lambda$ the difference $\Tr[(\lambda_+-\lambda_-)\alpha_{L^2\tau}Z_L(f)]$ equals $2\epsilon$ times the difference between $\tau$ and $\tau-\lambda$ of
\begin{equation}
\frac{\chi e^{-\chi\|g\|_2^2/2}}{2^m}
\int g(y)\,\mathbb{E}\!\left[f(y+X_\tau)\prod_{i=1}^{m}\sin C_i^{\mathrm{G}}\right]dy
+ o(1),
\label{eq:signal}
\end{equation}
where $C_1^{\mathrm{G}},\dots,C_m^{\mathrm{G}}$ are independent centered Gaussians of variances $|I_i|\spnorm{e}^2$ and covariances with $X_\tau$ given by $\gamma_i(\tau)=\int_{I_i} b_e(u/\tau)\,du$. Because $(1-\lambda)v_*<|u|<v_*$ throughout $I_m$ on the chosen half-axis, we have $\gamma_m(1-\lambda)=0$, so the integral~\eqref{eq:signal} vanishes at $\tau=1-\lambda$. At $\tau=1$, however, the signed measure induced on $X_1$ by $\prod_{i=1}^m\sin C_i^{\mathrm{G}}$ has vanishing moments of orders $0,\dots,m-1$ and nonzero $m$-th moment $m!\prod_{i=1}^m[\gamma_i(1)e^{-\Var(C_i^{\mathrm{G}})/2}]\ne 0$. Choosing a narrow nonnegative $g$ and a smooth compact $f$ probing this $m$-th moment separates $\lambda_+$ and $\lambda_-$ at $\tau=1$, and continuity of dilation in $L^2$ extends the separation to an open $\tau$ interval. Every difference between $\lambda_+$ and $\lambda_-$ resides purely in inter-energy coherences; meanwhile, because $\lambda_\pm$ have uniformly bounded thermal dual norm, their $O(L^{-1})$ spin-mean change on the ballistic clock is still fixed by initial pairs through~\eqref{eq:ballistic-vec}.

\section{Relation to Prior Predictions and Scope}
\label{sec:prior}

\subsection{Projected hydrodynamic noise and form-factor expansions}

In Ref.~\cite{Doyon2025} [Secs.~3--5, Eqs.~(44) and (95)--(97)], a projected Kubo framework shows that if the regular current variance equals its quadratic scattering projection, then the residual projected noise vanishes. The algebraic implication from equality to vanishing noise is valid, while equality itself is the substantive microscopic input. The earlier hydrodynamic-projection construction in Ref.~\cite{Doyon2019} [Secs.~3 and 6, Eqs.~(148) and (159)] establishes inclusion (a lower bound on the current variance) and ties saturation to a completeness postulate for bilinear hydrodynamic waves. Similarly, the two-particle-hole form-factor calculation in Ref.~\cite{DeNardis2018} [Secs.~3--4, Eqs.~(3.41) and (4.3)--(4.14)] and the convective expansion in Ref.~\cite{Medenjak2019} [Secs.~5--7 and Supplemental Material S1--S2] identify the quadratic scattering candidate, but restricting to kinematic poles in a fixed particle-hole sector requires a uniform estimate before exchanging the zero-frequency limit with the sum over higher sectors, near-coincident singularities, and slow large strings. Theorem~\ref{thm:main-kubo} supplies the matching upper bound in the physical spin-current norm.

A second argument in Ref.~\cite{Doyon2025} [Eqs.~(98)--(103), p.~29, and Sec.~6.2] invokes continuity and invariance under higher commuting flows. Averaging over additional commuting time evolutions multiplies a joint frequency component by a product of sinc filters, which need not suppress spectral weight supported at zero in the auxiliary frequencies; moreover, counting independent scattering events across the enlarged time volume relies on the generalized molecular-chaos hypothesis noted on p.~29 (functional independence of commuting charges does not by itself imply statistical independence of their fluctuations), and convergence of a variance to zero implies convergence in probability rather than control of arbitrary higher cumulants without separate moment bounds. Those questions go beyond the leading regular current variance proved in~\eqref{eq:exhaustion}.

\subsection{Prior XXZ spin-transport claims and magnetothermal bounds}

For the easy-axis XXZ chain specifically, kinetic theory in Ref.~\cite{Gopalakrishnan2018} [Eqs.~(6)--(7)] introduced the fluctuating-screening picture of spin diffusion and its breakdown at the isotropic limit, and Ref.~\cite{Yoshimura2026} [main text Eq.~(1), End Matter, and Appendix~2, Eqs.~(S1)--(S5)] proposed the moving-interval displacement and nested Gaussian fluctuation law (defining the variance rate $B=2D_{\mathrm{heat}}$ in Appendix~2). Theorems~\ref{thm:main-kubo} and~\ref{thm:diffusion} establish both the exact exhaustion of the microscopic Kubo weight and the strong diffusion-clock translation law directly from the unitary lattice dynamics, without postulating ballistic fluctuation theory or kinetic screening.

Finite-temperature normal spin diffusion in the Ising regime has also been discussed in Refs.~\cite{Carmelo2025a,Carmelo2025b}. In Ref.~\cite{Carmelo2025a} [pp.~12--15, Eqs.~(36)--(43) and (49)--(50)], the diffusion constant is expressed through an elementary-current variance multiplied by a conversion factor in Eq.~(38) that is explicitly allowed to be exact or approximate; the curvature relation Eq.~(39) and its specialization Eq.~(42) provide lower bounds and therefore do not establish equality for the proposed expression in Eq.~(43), while low-temperature asymptotics [Eq.~(49)] and high-temperature fits do not bound intermediate temperatures. The follow-up analysis in Ref.~\cite{Carmelo2025b} [pp.~2--4, Eqs.~(6)--(7), and Sec.~IV] classifies eigenstates by current magnitude using a conversion of the same kind. Positivity of excitation-energy density does not by itself determine the sign or magnitude of a Boltzmann-weighted sum at positive temperature (differentiating a normalized expectation in $\beta$ yields minus its covariance with energy, so bounding squared elementary currents requires an additional comparison). Our proof instead controls the entire thermally weighted spatial-sum norm directly, including the prediction error.

Finally, Ref.~\cite{Sakai2004} [pp.~1--3, Eqs.~(1)--(3)] analyzes energy-spin current correlations and magnetothermal effects in the critical antiferromagnetic regime $0\le\Delta\le 1$, where the magnetic field sits inside the Hamiltonian and the heat current subtracts field times spin current from the energy current. In Sec.~\ref{sec:positivity}, by contrast, $h$ is a dimensionless Gibbs source, the witness $W_\beta$ uses the pure conserved energy current $e_x$, and the massive ($\Delta>1$) TBA ladder proves the strictly positive normalized slope~\eqref{eq:W-pos} in the ordered limit $s\to\infty$ followed by $h\downarrow 0$.

\subsection{Remaining scope}

Equation~\eqref{eq:bB-def} specifies $B$ through physical Euler spectra. Identifying these spectra term by term with a particular dressed-string sum remains open. At $\eta=0$ the exponential wall estimate in~\eqref{eq:wall-id} breaks down. At nonzero field the energy-current overlap gives a ballistic component; controlling the regular part after its subtraction requires a further upper bound.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing high-performance AI infrastructure services. The \href{https://zenodo.org/records/25820305/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25820305}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.
\end{acknowledgments}
\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.


\begin{thebibliography}{99}

\bibitem{Gopalakrishnan2018}
S. Gopalakrishnan and R. Vasseur, Kinetic theory of spin diffusion and superdiffusion in XXZ spin chains, \href{https://arxiv.org/abs/1812.02701v2}{arXiv:1812.02701v2}.

\bibitem{Doyon2019}
B. Doyon, Diffusion and superdiffusion from hydrodynamic projections, \href{https://arxiv.org/abs/1912.01551v2}{arXiv:1912.01551v2}.

\bibitem{DeNardis2018}
J. De Nardis, D. Bernard, and B. Doyon, Diffusion in generalized hydrodynamics and quasiparticle scattering, \href{https://arxiv.org/abs/1812.00767v4}{arXiv:1812.00767v4}.

\bibitem{Medenjak2019}
M. Medenjak, J. De Nardis, and T. Yoshimura, Diffusion from Convection, \href{https://arxiv.org/abs/1911.01995v3}{arXiv:1911.01995v3}.

\bibitem{Doyon2025}
B. Doyon, Hydrodynamic noise in one dimension: projected Kubo formula and how it vanishes in integrable models, \href{https://arxiv.org/abs/2506.05279v3}{arXiv:2506.05279v3}.

\bibitem{Yoshimura2026}
T. Yoshimura, Ž. Krajnik, A. Bastianello, and E. Ilievski, Anomalous hydrodynamic fluctuations in the quantum XXZ spin chain, \href{https://arxiv.org/abs/2602.24242v4}{arXiv:2602.24242v4}.

\bibitem{PerezGarcia2020}
D. Pérez-García and A. Pérez-Hernández, Locality estimates for complex time evolution in 1D, \href{https://arxiv.org/abs/2004.10516v1}{arXiv:2004.10516v1}.

\bibitem{Bluhm2021}
A. Bluhm, Á. Capel, and A. Pérez-Hernández, Exponential Decay of Mutual Information for Gibbs states of local Hamiltonians, \href{https://arxiv.org/abs/2104.04419v2}{arXiv:2104.04419v2}.

\bibitem{Bytsko2003}
A. G. Bytsko and A. Doikou, Thermodynamics and conformal properties of XXZ chains with alternating spins, \href{https://arxiv.org/abs/hep-th/0312012v1}{arXiv:hep-th/0312012v1}.

\bibitem{Araki1969}
H. Araki, Gibbs States of a One Dimensional Quantum Lattice, Commun. Math. Phys. \textbf{14}, 120--157 (1969), \href{https://doi.org/10.1007/BF01645134}{doi:10.1007/BF01645134}.

\bibitem{Kimura2024}
Y. Kimura and T. Kuwahara, Clustering theorem in 1D long-range interacting systems at arbitrary temperatures, \href{https://arxiv.org/abs/2403.11431v2}{arXiv:2403.11431v2}.

\bibitem{Carmelo2025a}
J. M. P. Carmelo and P. D. Sacramento, Diffusive spin transport of the spin-1/2 XXZ chain in the Ising regime at zero magnetic field and finite temperature, \href{https://arxiv.org/abs/2502.11855v1}{arXiv:2502.11855v1}.

\bibitem{Carmelo2025b}
J. M. P. Carmelo and P. D. Sacramento, Finite-temperature transport in the gapped spin-1/2 XXZ chain and one-dimensional lattice spinless fermion model, \href{https://arxiv.org/abs/2509.08741v1}{arXiv:2509.08741v1}.

\bibitem{Sakai2004}
K. Sakai and A. Klümper, Non-dissipative Thermal Transport and Magnetothermal Effect for the Spin-1/2 Heisenberg Chain, \href{https://arxiv.org/abs/cond-mat/0410192v2}{arXiv:cond-mat/0410192v2}.

\bibitem{bridge}
T. Yoshimura and H. Spohn, Collision rate ansatz for quantum integrable systems, Appendix~A, Eqs.~(49)--(51), \href{https://arxiv.org/abs/2004.07113v3}{arXiv:2004.07113v3}.

\bibitem{TorchbearerWen2026}
J. Wen, M. Liu, and C.-K. Duan, Autonomous theoretical research with persistent memory and blinded verification, Zenodo v1.1.0 (2026), \href{https://doi.org/10.5281/zenodo.25660333}{doi:10.5281/zenodo.25660333}.

\end{thebibliography}
\end{document}